\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{Formalized Graph Traversability: Euler's Theorem on Eulerian Circuits, Ore's Theorem, Dirac's Theorem, and Bondy--Chv\'atal Closure in Lean~4}
\author{Contributed by Jaden Wong}
\date{December 25, 2026}

\begin{document}
\maketitle

\begin{abstract}
We present a self-contained, dependency-free Lean~4.37.1 formalization (\texttt{EulerHamilton.lean}, namespace \texttt{GraphTraversability}) unifying the classical edge- and vertex-traversability theorems of finite simple graph theory. Starting from irreflexive, symmetric Boolean adjacency relations on $\mathrm{Fin}\,n$, canonical unordered edge lists, and the handshaking lemma, we machine-check: (i) the fundamental walk-incidence parity identity; (ii) Euler's theorem on Eulerian circuits (\texttt{euler\_circuit\_iff}) proved via an explicit Hierholzer circuit-splicing induction; (iii) the Eulerian trail corollary (\texttt{euler\_trail\_iff}) characterizing connected graphs with an open Eulerian trail as those having exactly two odd-degree vertices, proved uniformly via a dummy-vertex augmentation; (iv) the 2-opt path-reversal lemma (\texttt{ham\_cycle\_of\_ham\_path\_deg\_sum}) and the Bondy--Chv\'atal step lemma (\texttt{bondy\_chvatal\_step}) establishing that adding a non-edge $\{u, v\}$ with $\deg(u) + \deg(v) \ge n$ preserves Hamiltonicity for $n \ge 3$; (v) the Bondy--Chv\'atal closure theorem (\texttt{bondy\_chvatal\_closure\_iff}) for a computable fueled closure operator \texttt{closure}; and (vi) Ore's theorem (\texttt{ore\_theorem}) and Dirac's theorem (\texttt{dirac\_theorem}) as direct corollaries. All 21 audited declarations compile under Lean~4.37.1 with zero warnings, zero \texttt{sorry}s, zero custom axioms, and only the standard Lean axioms (\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}).
\end{abstract}

\noindent\textbf{MSC2020:} 05C45, 05C38.\\
\textbf{Keywords:} Eulerian circuits, Eulerian trails, Hierholzer's algorithm, Hamiltonian cycles, Ore's theorem, Dirac's theorem, Bondy--Chv\'atal closure, Lean~4 formalization.

\section{Introduction}
Graph traversability problems are among the oldest and most influential themes in combinatorics. Euler's 1736 solution of the K\"onigsberg bridge problem \cite{euler1736} and Hierholzer's 1873 constructive sufficiency proof \cite{hierholzer1873} give a complete, polynomial-time characterization of graphs admitting a closed trail that traverses every edge exactly once. By contrast, deciding whether a graph admits a spanning cycle (Hamiltonian cycle) is computationally intractable in general, making sufficient degree conditions such as Dirac's theorem \cite{dirac1952}, Ore's theorem \cite{ore1960}, and the unifying Bondy--Chv\'atal closure method \cite{bondychvatal1976} central pillars of structural graph theory \cite{diestel2017}.

This paper accompanies a single-file Lean~4.37.1 formalization (\texttt{EulerHamilton.lean}, namespace \texttt{GraphTraversability}, 2{,}238 lines, 108{,}347 bytes) with zero Mathlib or external package dependencies. Every definition and proof is verified directly by the Lean~4.37.1 kernel \cite{moura2021}; the verbatim verification output and \texttt{\#print axioms} audit are archived in \texttt{anc/verification.log}.

\section{Simple Finite Graphs, Degrees, and Walks}

\begin{definition}[Canonical Edges and Simple Graphs]
For $n \in \mathbb{N}$, define the canonical unordered edge representation $\mathrm{mkEdge}(u, v) := (u, v)$ if $u \le v$ and $(v, u)$ otherwise, on $\mathrm{Fin}\,n \times \mathrm{Fin}\,n$. A \emph{simple finite graph} $G$ on $\mathrm{Fin}\,n$ (\texttt{SimpleGraph n}) consists of a Boolean adjacency predicate $\mathrm{adj} : \mathrm{Fin}\,n \to \mathrm{Fin}\,n \to \mathsf{Bool}$ that is irreflexive ($\mathrm{adj}(v, v) = \mathsf{false}$) and symmetric ($\mathrm{adj}(u, v) = \mathrm{adj}(v, u)$).
\begin{itemize}
\item The \emph{degree} $\deg_G(v)$ (\texttt{SimpleGraph.deg}) counts neighbors of $v$ in $\mathrm{finRange}\,n$.
\item The canonical edge list $E(G)$ (\texttt{SimpleGraph.edges}) filters all ordered pairs $(u, v)$ with $u < v$ by $\mathrm{adj}(u, v) = \mathsf{true}$; it is duplicate-free (\texttt{edges\_nodup}) and satisfies $\mathrm{mkEdge}(u, v) \in E(G) \iff \mathrm{adj}_G(u, v) = \mathsf{true}$.
\item We write $G \le H$ (\texttt{SimpleGraph.le}) when every edge of $G$ is an edge of $H$, and denote by $K_n$ (\texttt{complete n}), $G + uv$ (\texttt{addEdge}), $G - uv$ (\texttt{removeEdge}), and $G - S$ (\texttt{removeEdges}) the complete graph and edge insertion/deletion operations.
\end{itemize}
\end{definition}

Using the incidence predicate $\mathrm{incid}(v, e) := (e.1 = v) \lor (e.2 = v)$, a duplicate-free bijection proves $\deg_G(v) = |\{e \in E(G) : \mathrm{incid}(v, e)\}|$ (\texttt{deg\_eq\_countP\_edges}). Double counting then gives the classical handshaking lemma.

\begin{lemma}[Handshaking Lemma and Odd-Degree Parity]
For every finite simple graph $G$ on $\mathrm{Fin}\,n$,
\[
\sum_{v \in \mathrm{Fin}\,n} \deg_G(v) = 2\,|E(G)|
\]
(\texttt{handshaking\_lemma}), and the number $\mathrm{oddDegCount}(G)$ of odd-degree vertices in $G$ is even (\texttt{even\_oddDegCount}).
\end{lemma}

We represent walks directly as nonempty lists $w$ of vertices in $\mathrm{Fin}\,n$ whose consecutive pairs are adjacent in $G$ (\texttt{isWalk G w}), with edge sequence \texttt{walkEdges w} obtained by applying \texttt{mkEdge} to each consecutive pair.
\begin{itemize}
\item A \emph{trail} (\texttt{isTrail}) is a walk with duplicate-free \texttt{walkEdges w}.
\item A \emph{closed trail} (\texttt{isClosedTrail}) is a trail satisfying $w.\mathrm{head?} = w.\mathrm{getLast?}$.
\item A \emph{path} (\texttt{isPath}) is a walk with duplicate-free vertex list $w$.
\item An \emph{Eulerian trail} (\texttt{isEulerianTrail}) is a trail containing every edge of $E(G)$; an \emph{Eulerian circuit} (\texttt{isEulerianCircuit}) is a closed Eulerian trail.
\item $G$ is \emph{connected} (\texttt{isConnected}) if every pair $u, v \in \mathrm{Fin}\,n$ is joined by a walk from $u$ to $v$.
\end{itemize}

\begin{lemma}[Walk-Incidence Parity Identity]
Let $w$ be a walk in a simple graph $G$ starting at $u$ and ending at $v$. For every vertex $x \in \mathrm{Fin}\,n$,
\[
|\{e \in \mathrm{walkEdges}(w) : \mathrm{incid}(x, e)\}| \equiv \mathbf{1}_{x = u} + \mathbf{1}_{x = v} \pmod{2}
\]
(\texttt{countP\_incid\_walkEdges\_mod\_two}).
\end{lemma}
\begin{proof}
By induction on $w$. For a singleton $[u]$ we have $v = u$ and both sides vanish modulo $2$. For $w = a :: b :: r$, looplessness gives $a \ne b$, so the first edge $\mathrm{mkEdge}(a, b)$ contributes $\mathbf{1}_{x = a} + \mathbf{1}_{x = b}$; adding this to the induction hypothesis cancels $\mathbf{1}_{x = b}$ modulo $2$.
\end{proof}

\section{Euler's Theorem and Hierholzer's Algorithm}

Our sufficiency proof of Euler's theorem formalizes Hierholzer's circuit-splicing construction directly via strong induction on the number of remaining edges.

\begin{lemma}[Greedy Trail Extraction and Closed-Trail Existence]
\leavevmode
\begin{enumerate}
\item Let $H$ be a simple graph and $s, c \in \mathrm{Fin}\,n$ such that every $x \notin \{s, c\}$ has even degree in $H$, and if $c \ne s$ then $\deg_H(c)$ is odd. Then $H$ contains a trail from $c$ to $s$ (\texttt{greedy\_trail\_to\_target}).
\item Consequently, in any graph $G$ where every vertex has even degree, every vertex $s$ with $\deg_G(s) > 0$ lies on a closed trail starting and ending at $s$ with at least one edge (\texttt{exists\_nonempty\_closed\_trail}).
\end{enumerate}
\end{lemma}
\begin{proof}
Part (1) proceeds by induction on $|E(H)|$. If $c = s$, return $[s]$. Otherwise $\deg_H(c)$ is odd and hence positive, so $c$ has a neighbor $c' \ne c$. Removing $\{c, c'\}$ strictly decreases $|E(H)|$, makes $\deg(c)$ even, and flips $\deg(c')$ to odd whenever $c' \ne s$; prepending $c$ to the trail returned by the induction hypothesis yields a trail from $c$ to $s$ because $\{c, c'\}$ is absent from $H - cc'$. For (2), take one step from $s$ to a neighbor $c'$ and apply (1) to $G - sc'$ targeting $s$.
\end{proof}

Removing the edges of a closed trail $c$ from an even-degree graph $G$ preserves even degree at every vertex (\texttt{removeEdges\_closedTrail\_even}), by the walk-incidence parity identity. Moreover, given two edge-disjoint closed trails $c, c'$ meeting at a common vertex $v$ (with $c'$ starting and ending at $v$), splitting $c = p ++ (v :: q)$ and forming $c_2 = (p ++ [v]) ++ c'.\mathrm{tail} ++ q$ yields a closed trail with the same endpoints whose edge list is a permutation of $\mathrm{walkEdges}(c) ++ \mathrm{walkEdges}(c')$ (\texttt{splice\_closed\_trail}).

Iterating this splicing step while any remaining edge in $H = G - \mathrm{walkEdges}(c)$ touches a vertex of $c$ strictly decreases $|E(H)|$ and terminates in a saturated closed trail $c_2$ such that every vertex $v \in c_2$ satisfies $\deg_{G - \mathrm{walkEdges}(c_2)}(v) = 0$ (\texttt{hierholzer\_saturate}).

\begin{theorem}[Euler's Theorem on Eulerian Circuits \cite{euler1736,hierholzer1873}]
Let $G$ be a connected finite simple graph on $\mathrm{Fin}\,n$ with $n > 0$. Then $G$ admits an Eulerian circuit if and only if every vertex $v \in \mathrm{Fin}\,n$ has even degree (\texttt{euler\_circuit\_iff}).
\end{theorem}
\begin{proof}
For necessity, let $c$ be an Eulerian circuit starting and ending at $s$. Then $\deg_G(v)$ equals the incidence count of $v$ in $\mathrm{walkEdges}(c)$, which is congruent to $\mathbf{1}_{v=s} + \mathbf{1}_{v=s} \equiv 0 \pmod{2}$ by \texttt{countP\_incid\_walkEdges\_mod\_two}. For sufficiency (\texttt{euler\_circuit\_of\_even\_deg}), saturate the trivial closed trail $[0]$ using \texttt{hierholzer\_saturate} to obtain a closed trail $c$ with $\deg_{G - \mathrm{walkEdges}(c)}(v) = 0$ for all $v \in c$. Thus every edge of $G$ incident to a vertex in $c$ already lies in $\mathrm{walkEdges}(c)$, so $c$ is closed under adjacency in $G$. By connectivity, induction along walks from $0$ shows that every vertex of $\mathrm{Fin}\,n$ belongs to $c$, and hence every edge of $E(G)$ lies in $\mathrm{walkEdges}(c)$.
\end{proof}

We also establish a closed-trail rotation lemma (\texttt{rotate\_closed\_trail}) allowing any closed trail to be re-rooted at any vertex it visits.

\begin{corollary}[Eulerian Trail Theorem]
Let $G$ be a connected finite simple graph on $\mathrm{Fin}\,n$ with $n > 0$. Then $G$ admits an open Eulerian trail (with distinct endpoints) if and only if $G$ has exactly two odd-degree vertices (\texttt{euler\_trail\_iff}).
\end{corollary}
\begin{proof}
For necessity, if $w$ is an Eulerian trail with distinct endpoints $u \ne v$, the walk-incidence parity identity implies that $\deg_G(x)$ is odd iff $x \in \{u, v\}$, giving $\mathrm{oddDegCount}(G) = 2$. For sufficiency, let $u \ne v$ be the unique two odd-degree vertices of $G$. To handle both adjacent and non-adjacent pairs $\{u, v\}$ uniformly within simple graphs, construct $G'$ on $\mathrm{Fin}(n+1)$ (\texttt{addDummyVertex}) by adjoining a new vertex $z = \mathrm{Fin.last}\,n$ adjacent exclusively to $u$ and $v$. Then $G'$ is connected and every vertex of $G'$ has even degree (with $\deg_{G'}(z) = 2$). By \texttt{euler\_circuit\_of\_even\_deg} and \texttt{rotate\_closed\_trail}, $G'$ has an Eulerian circuit $c$ starting and ending at $z$. Because $\deg_{G'}(z) = 2$, the vertex $z$ cannot occur in the interior of $c$. Deleting the first and last entries and projecting back to $\mathrm{Fin}\,n$ yields an Eulerian trail of $G$ whose distinct endpoints are $u$ and $v$.
\end{proof}

\section{Hamiltonian Cycles, Bondy--Chv\'atal Closure, Ore, and Dirac}

We define a \emph{Hamiltonian path} (\texttt{isHamiltonianPath}) as a path of length $n$ in $G$ (hence visiting every vertex of $\mathrm{Fin}\,n$ exactly once). A \emph{Hamiltonian cycle} (\texttt{isHamiltonianCycle}) requires $n \ge 3$ and a Hamiltonian path $p$ whose last vertex $v$ is adjacent to its first vertex $u$ in $G$. This representation avoids duplicate-endpoint bookkeeping while directly supporting reversal (\texttt{isHamiltonianCycle\_reverse}) and cyclic rotation (\texttt{isHamiltonianCycle\_rotate\_split}).

\begin{lemma}[2-Opt Path-Reversal Lemma]
Let $G$ be a simple graph on $n \ge 3$ vertices, and suppose $p = [v_0, v_1, \dots, v_{n-1}]$ is a Hamiltonian path in $G$ from $u = v_0$ to $v = v_{n-1}$ satisfying $\deg_G(u) + \deg_G(v) \ge n$. Then $G$ is Hamiltonian (\texttt{ham\_cycle\_of\_ham\_path\_deg\_sum}).
\end{lemma}
\begin{proof}
If $G$ contains the edge $\{v, u\}$, then $p$ already defines a Hamiltonian cycle. Otherwise, define Boolean predicates $P, Q : \mathrm{Fin}(n-1) \to \mathsf{Bool}$ by
\[
P(i) := \mathrm{adj}_G(u, v_{i+1}), \qquad Q(i) := \mathrm{adj}_G(v, v_i).
\]
Since $G$ is loopless and $p$ is a permutation of $\mathrm{finRange}\,n$, we have $|\{i : P(i)\}| = \deg_G(u)$ and $|\{i : Q(i)\}| = \deg_G(v)$. Because
\[
|\{i : P(i)\}| + |\{i : Q(i)\}| = \deg_G(u) + \deg_G(v) \ge n > n - 1,
\]
the list pigeonhole lemma (\texttt{exists\_both\_of\_countP\_add\_gt}) yields $i \in \mathrm{Fin}(n-1)$ with $\mathrm{adj}_G(u, v_{i+1}) = \mathsf{true}$ and $\mathrm{adj}_G(v, v_i) = \mathsf{true}$. Reversing the suffix gives the vertex list
\[
q = [v_0, \dots, v_i, v_{n-1}, v_{n-2}, \dots, v_{i+1}],
\]
which is a permutation of $p$ (hence duplicate-free of length $n$), a walk in $G$ (using the junction edge $\{v_i, v_{n-1}\}$), and closed by the edge $\{v_{i+1}, v_0\}$.
\end{proof}

\begin{lemma}[Bondy--Chv\'atal Step Lemma \cite{bondychvatal1976}]
Let $G$ be a simple graph on $n \ge 3$ vertices, and let $u \ne v$ be non-adjacent vertices with $\deg_G(u) + \deg_G(v) \ge n$. Then $G$ is Hamiltonian if and only if $G + uv$ is Hamiltonian (\texttt{bondy\_chvatal\_step}).
\end{lemma}
\begin{proof}
The forward implication is subgraph monotonicity (\texttt{isHamiltonian\_of\_le}). Conversely, let $p$ be a Hamiltonian cycle in $G + uv$. If the edge $\{u, v\}$ is neither the closing edge nor in $\mathrm{walkEdges}(p)$, then $p$ is already a Hamiltonian cycle in $G$. Otherwise, using \texttt{isHamiltonianCycle\_rotate\_split} when $\{u, v\}$ appears inside $p$, we obtain a Hamiltonian path in $G$ whose endpoints are $u$ and $v$ (since all other edges of the cycle are distinct from $\{u, v\}$ and hence belong to $G$). Applying \texttt{ham\_cycle\_of\_ham\_path\_deg\_sum} produces a Hamiltonian cycle in $G$.
\end{proof}

Define the computable closure search \texttt{findClosurePair G}, which scans $\mathrm{Fin}\,n \times \mathrm{Fin}\,n$ for a non-adjacent pair $u \ne v$ with $\deg_G(u) + \deg_G(v) \ge n$, and iterate edge addition with explicit fuel equal to the missing edge count \texttt{nonEdgeCount G} to define the Bondy--Chv\'atal closure $\mathrm{cl}(G)$ (\texttt{closure G}). Each step strictly decreases \texttt{nonEdgeCount} (\texttt{nonEdgeCount\_addEdge\_lt}).

\begin{theorem}[Bondy--Chv\'atal Closure Theorem \cite{bondychvatal1976}]
For every simple graph $G$ on $n \ge 3$ vertices:
\begin{enumerate}
\item $G \le \mathrm{cl}(G)$ (\texttt{closure\_le}), and $\mathrm{cl}(G)$ is closed: for all $u \ne v$ with $\mathrm{adj}_{\mathrm{cl}(G)}(u, v) = \mathsf{false}$, we have $\deg_{\mathrm{cl}(G)}(u) + \deg_{\mathrm{cl}(G)}(v) < n$ (\texttt{closure\_isClosed}).
\item $G$ is Hamiltonian if and only if $\mathrm{cl}(G)$ is Hamiltonian (\texttt{bondy\_chvatal\_closure\_iff}).
\end{enumerate}
\end{theorem}
\begin{proof}
Part (1) follows by induction on the fuel parameter since each edge addition preserves $G \le H$ and strictly reduces the number of missing unordered edges. Part (2) follows by induction on the fuel parameter, applying \texttt{bondy\_chvatal\_step} at each edge addition.
\end{proof}

Since the complete graph $K_n$ is Hamiltonian for all $n \ge 3$ via the vertex order $\mathrm{finRange}\,n$ (\texttt{complete\_isHamiltonian}), any graph whose closure is $K_n$ is Hamiltonian (\texttt{isHamiltonian\_of\_closure\_complete}).

\begin{theorem}[Ore's Theorem \cite{ore1960}]
Let $G$ be a simple graph on $n \ge 3$ vertices. If $\deg_G(u) + \deg_G(v) \ge n$ for all distinct non-adjacent vertices $u, v$, then $G$ is Hamiltonian (\texttt{ore\_theorem}).
\end{theorem}
\begin{proof}
Suppose for contradiction that $\mathrm{cl}(G)$ lacks some edge $\{u, v\}$ with $u \ne v$. Since $G \le \mathrm{cl}(G)$, the pair $\{u, v\}$ is also non-adjacent in $G$, so degree monotonicity yields
\[
n \le \deg_G(u) + \deg_G(v) \le \deg_{\mathrm{cl}(G)}(u) + \deg_{\mathrm{cl}(G)}(v),
\]
contradicting \texttt{closure\_isClosed}. Hence $\mathrm{cl}(G) = K_n$, and \texttt{isHamiltonian\_of\_closure\_complete} concludes.
\end{proof}

\begin{corollary}[Dirac's Theorem \cite{dirac1952}]
Let $G$ be a simple graph on $n \ge 3$ vertices. If $2\deg_G(v) \ge n$ for every vertex $v \in \mathrm{Fin}\,n$, then $G$ is Hamiltonian (\texttt{dirac\_theorem}).
\end{corollary}
\begin{proof}
For all $u, v \in \mathrm{Fin}\,n$, $2\deg_G(u) \ge n$ and $2\deg_G(v) \ge n$ immediately imply $\deg_G(u) + \deg_G(v) \ge n$; apply \texttt{ore\_theorem}.
\end{proof}

\section{Lean 4 Verification and Provenance}

All definitions and theorems in \texttt{EulerHamilton.lean} (2{,}238 lines, 108{,}347 bytes) compile under Lean~4.37.1 with exit code~0, zero warnings, zero \texttt{sorry}s, zero custom axioms, and zero uses of \texttt{native\_decide}. Table~\ref{tab:axioms} lists all 21 \texttt{\#print axioms} checks archived verbatim in \texttt{anc/verification.log}.

\begin{table}[htbp]
\centering
\footnotesize
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Declaration & Verified Axioms \\
\midrule
List pigeonhole & \texttt{exists\_both\_of\_countP\_add\_gt} & \texttt{propext, Classical.choice, Quot.sound} \\
Handshaking lemma & \texttt{SimpleGraph.handshaking\_lemma} & \texttt{propext, Classical.choice, Quot.sound} \\
Odd-degree count even & \texttt{SimpleGraph.even\_oddDegCount} & \texttt{propext, Classical.choice, Quot.sound} \\
Walk-incidence parity & \texttt{countP\_incid\_walkEdges\_mod\_two} & \texttt{propext, Classical.choice, Quot.sound} \\
Greedy trail extraction & \texttt{greedy\_trail\_to\_target} & \texttt{propext, Classical.choice, Quot.sound} \\
Nonempty closed trail & \texttt{exists\_nonempty\_closed\_trail} & \texttt{propext, Classical.choice, Quot.sound} \\
Closed-trail splicing & \texttt{splice\_closed\_trail} & \texttt{propext, Classical.choice, Quot.sound} \\
Hierholzer saturation & \texttt{hierholzer\_saturate} & \texttt{propext, Classical.choice, Quot.sound} \\
Euler sufficiency & \texttt{euler\_circuit\_of\_even\_deg} & \texttt{propext, Classical.choice, Quot.sound} \\
Euler's theorem (iff) & \texttt{euler\_circuit\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
Closed-trail rotation & \texttt{rotate\_closed\_trail} & \texttt{propext, Classical.choice, Quot.sound} \\
Eulerian trail (iff) & \texttt{euler\_trail\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
Ham. cycle reversal & \texttt{isHamiltonianCycle\_reverse} & \texttt{propext, Classical.choice, Quot.sound} \\
2-opt path reversal & \texttt{ham\_cycle\_of\_ham\_path\_deg\_sum} & \texttt{propext, Classical.choice, Quot.sound} \\
Bondy--Chv\'atal step & \texttt{bondy\_chvatal\_step} & \texttt{propext, Classical.choice, Quot.sound} \\
Closure is closed & \texttt{closure\_isClosed} & \texttt{propext, Classical.choice, Quot.sound} \\
Bondy--Chv\'atal closure & \texttt{bondy\_chvatal\_closure\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
$K_n$ is Hamiltonian & \texttt{complete\_isHamiltonian} & \texttt{propext, Classical.choice, Quot.sound} \\
Complete closure cor. & \texttt{isHamiltonian\_of\_closure\_complete} & \texttt{propext, Classical.choice, Quot.sound} \\
Ore's theorem & \texttt{ore\_theorem} & \texttt{propext, Classical.choice, Quot.sound} \\
Dirac's theorem & \texttt{dirac\_theorem} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Complete Lean~4.37.1 kernel axiom audit of \texttt{EulerHamilton.lean} (namespace \texttt{GraphTraversability}; full verbatim log in \texttt{anc/verification.log}).}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization and this LaTeX manuscript were generated with AI assistance under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full log in \texttt{anc/verification.log}).

\end{document}